\documentclass[10pt,a4paper]{amsart}
\ifdefined\pdfmapfile
\pdfmapfile{+cm.map}
\pdfmapfile{+cmextra.map}
\pdfmapfile{+symbols.map}
\pdfmapfile{+euler.map}
\pdfmapfile{+latxfont.map}
\pdfmapfile{+lm.map}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[a4paper,textwidth=427pt,textheight=731pt,top=54pt,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Coherent roots and simultaneous Fontaine jets},pdfauthor={Lucas Duchet-Annez}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}

\newcommand{\OO}{\mathcal O}
\newcommand{\Gal}{\operatorname{Gal}}
\title{Coherent roots and simultaneous Fontaine jets}
\author{Lucas Duchet-Annez}
\address{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\begin{document}
\begin{abstract}
Let \(D\) be the integral monoid algebra on coherent systems of
nonzero algebraic-integer roots. Its completion at a rational prime
and the augmentation ideal is the Fontaine ring for the corresponding
completion of the algebraic integers, retaining all places above that
prime. We describe the common conormal and prove that its
cyclotomic submodule gives every finite reduction but is not a direct
summand. At any order, the rational kernel of joint Fontaine-jet
evaluation is generated by quadratic relations on the finite adele
part. For distinct rational marks we compute instead the integral
joint image: successive congruences are indexed by prime-power
chains, and an explicit filtration measures the obstruction for
thickened marks.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

A choice of prime is built into the usual definition of a Fontaine ring.
We fix instead one monoid of compatible roots in the algebraic integers
and compare its monoid algebra with the Fontaine rings at all rational
primes. This leads to two questions. At one fixed mark, what part of
its infinitesimal neighbourhood can the family of local jets detect?
At finitely many distinct marks, what congruences must their
values satisfy to come from one integral element?

The completion argument is in the tradition of Cuntz--Deninger
\cite{CD,CDR}, who construct Witt vectors from multiplicative monoid
presentations. Deninger--Mellit \cite{DM} study kernels of maps from
monoid presentations to big Witt rings. We instead use one
characteristic-zero monoid, independent of the prime, complete along
the sum of the prime and an augmentation ideal, and calculate the
\emph{joint} kernels of the resulting Fontaine-jet evaluations.
Le Blanc \cite[\S\S3--4]{LBL} obtains prime-power incidence,
finite Witt-chain interpolation and period thickenings for
cyclotomic branches. The marked calculation here works over the
full ring of algebraic integers and gives the cokernel for powers
of the ordinary augmentation ideals; the sparse congruence pattern
is not itself new. The perfectoid facts needed locally are those of
Bhatt--Morrow--Scholze \cite[\S3]{BMS}. In particular, Bhatt--Morrow--Scholze \cite[Lemma~3.12]{BMS}
give a finite product of translates on one Fontaine ring, and
Le Blanc \cite[\S8.5, proof of Lemma~8.9]{LBL} identifies the
intersection along one completed cyclotomic ray. Our joint
evaluation at a fixed mark instead varies the rational prime.

Theorem~\ref{completion} gives the local presentation. At a single
mark the resulting conormal has a nonsplit cyclotomic submodule
carrying every finite reduction (Theorem~\ref{extension} and
Corollary~\ref{nonsplit}). The rational joint kernel at every jet
order is generated by quadrics encoding multiplication of finite
adeles (Theorem~\ref{alljets}). In particular, first-order evaluation
is jointly injective but second-order evaluation is not.
Theorem~\ref{simple} gives an integral description at finitely many
rational marks. At each prime the marks separate into prime-power
chains. The exponent in each successive congruence counts earlier
marks rather than the gaps between their exponents. The same
calculation describes the graded cokernel for marks of arbitrary
thickness. For example, the values \((0,0,p)\) at marks \(1,p,p^2\)
satisfy every pairwise condition but do not come from a global element.

These comparisons concern rings and finite jets; they do not
construct an absolute arithmetic space or give a reciprocity law.

\section{A single integral presentation}
Fix an algebraic closure \(K\) of \(\Q\), with integers \(B\). Put
\[
 M=\{(x_n)_{n\ge1}:x_n\in B\setminus\{0\},\
             x_{mn}^{\,m}=x_n\},\qquad
 D=\Z[M],\quad \theta\langle x\rangle=x_1,\quad H=\ker\theta .
\]
Brackets \(\langle\ \rangle\) are monoid basis symbols. Coherent
roots exist by successively taking roots along factorials. Thus
\(\theta:D\to B\) is onto. Powering by each positive integer \(m\)
is an automorphism \(F_m\), with inverse given by shifting the index
\(n\) to \(mn\). In particular the monoid is cancellative and its
group completion is torsion-free. The ring is a domain, by embedding
each finite calculation into the group algebra of a finitely generated
free abelian group. These constructions commute with the action of
\(G=\Gal(K/\Q)\), treated initially as an abstract group. A coherent
tower need not have an open stabilizer.

For a prime \(p\) put \(S_p=\lim_m B/p^m\),
\(A_p=W(S_p^\flat)\), \(I_p=\ker(\theta_p:A_p\to S_p)\).
These rings retain \emph{all} primes of \(K\) over \(p\). There is
a map
\[
  w_p:D\longrightarrow A_p,\qquad
  \langle x\rangle\longmapsto [(x_{p^j}\bmod p)_{j\ge0}],
\]
where the square brackets are Teichmüller lifts. It intertwines
\(F_p\) with Witt Frobenius and \(\theta_p w_p\) with \(\theta\)
followed by completion. This uses actual roots, so the sharp of the
displayed sequence is exactly \(x_1\).

\begin{thm}\label{completion}
For every prime and all positive \(m,n,r\), the maps induced by
\(w_p\) are isomorphisms
\[
 D/(p,H)^r \simeq A_p/(p,I_p)^r,\qquad
 D/(p^m,H^n)\simeq A_p/(p^m,I_p^n).
\]
In particular the \((p,H)\)-adic completion of \(D\) is \(A_p\).
For \(C=H/H^2\) one has \(C/p^m C\simeq (I_p/I_p^2)/p^m\).
\end{thm}
\begin{proof}
The ring \(S_p\) is \(p\)-torsion-free with \(S_p/p=B/p\), by
torsion-freeness of \(B\). Choose \(u\in M\) with \(u_1=p\).
Frobenius \(B/(u_p)\to B/p\) is bijective. Surjectivity follows by
taking roots, and if \(a^p\in pB\) then \(a/u_p\) is integral.
Thus \(S_p\) is integral perfectoid. In the perfectoid description
of \cite[\S3]{BMS}, \(I_p\) is generated by
\(\xi=w_p(\langle u\rangle)-p\). Modulo \(p\) its image is regular
in the tilt and the tilt is complete for its powers. Equivalently
one reads the tilt as the inverse limit of the successive quotients
by the powers \(p^j\) of that tilt parameter, using Frobenius.
Consequently \(A_p\) is complete and separated for \((p,\xi)\).
This last assertion also follows by induction on Witt length and
then taking the inverse limit.

Write \(J=(p,H)\), \(z=\langle u\rangle\) and use bars for reduction
modulo \(p\). The ring \(\bar D\) is perfect. For \(a\in\bar J\)
write \(a=b^p\). The image of \(b\) in \(B/p\) is divisible by
\(u_p\), by the preceding integrality argument. Lift the other
factor to \(c\in\bar D\). Then
\[
       a=\bar z c^p+(b-\bar z^{1/p}c)^p
          \in (\bar z)+\bar J^p .
\]
Thus \(J/J^2\) is generated by \(p,z-p\). The composite
\[
 (B/p)[P,X]\longrightarrow {\rm gr}_J D
       \longrightarrow {\rm gr}_{(p,\xi)}A_p
\]
is an isomorphism by regularity of \(p,\xi\). The first arrow is
surjective, so both are isomorphisms. Successive short exact
sequences give the first comparison without a Noetherian hypothesis.

Now \(J^{m+n-1}\subset(p^m,H^n)\). In the corresponding truncated
ring \(H\) maps onto the image of \((\xi)\), since it maps into
that ideal and \(z-p\in H\) maps to \(\xi\). Quotienting gives the
second comparison. Take the kernels from \(n=2\) to \(n=1\), using
\(H\cap p^mD=p^mH\) and the analogous fact in \(A_p\).
\end{proof}

This is related to the monoid completion of Cuntz and Deninger
\cite{CD}. Here the monoid precedes the choice of prime and the
joint quotient keeps both the integer and the Fontaine parameter.

\section{The cyclotomic part of the conormal}
Let \(T=\ker(M\to B\setminus\{0\})=\lim_n\mu_n(K)\) with transition
by powers. Fix a generator \(e\) of this free rank-one
\(\widehat{\Z}\)-module temporarily. Write
\[
 \mu_e=\langle e\rangle-1,\qquad
 v_{p,e}=\langle e^{1/p}\rangle-1,\qquad
 c_{p,e}=\sum_{a=0}^{p-1}\langle e^{1/p}\rangle^a .
\]
Then \(\mu_e=v_{p,e}c_{p,e}\), \(c_{p,e}\in H\) and
\(\theta(v_{p,e})=e_p-1\), where \(e_p\) here denotes the
coordinate of order \(p\). In the \(p\)-th completion \(c_{p,e}\)
generates \(I_p\). Indeed it vanishes under \(\theta_p\), and its
Witt Frobenius-preimage variable \(\langle e^{1/p}\rangle\) has
Teichmüller image. The polynomial \(1+X+\cdots+X^{p-1}\)
at this lift is the usual cyclotomic generator
\cite[\S3]{BMS}. Equivalently its reduction is
\((X-1)^{p-1}\), a tilt parameter of valuation one in the
normalization \(v(p)=1\) at every place. The same formula includes
\(p=2\).

Let \(V=\Omega^1_{D/\Z}\otimes_D K\) via \(\theta\).
There is a canonical identification
\(V=K\otimes_\Z M^{\rm gp}\) by logarithmic differentiation,
since every basis element has nonzero value in \(K\).
Let \(W\) be the \(K\)-span in \(V\) of \(d\log T\).
In particular \(W\) need not be a line. Tensoring the abstract
group \(\widehat{\Z}(1)\) with \(K\) differs from taking its
one-dimensional local realizations.

\begin{lem}\label{embed}
The conormal differential embeds \(C\) into \(V\), and
\(C\otimes_B K=V\).
\end{lem}
\begin{proof}
First \(\Omega^1_{D/\Z}\) is uniquely divisible by each prime
\(p\). On differentials \(dF_p\) is \(p\) times the semilinear
map \(d\langle x\rangle\mapsto
\langle x\rangle^{p-1}d\langle x\rangle\), well-defined by the
monoid product relations. Since \(dF_p\) is bijective, multiplication
by \(p\) is bijective as well. After tensoring with \(B\) this
already gives a \(K\)-space, as \(B\otimes\Q=K\).

To check injectivity, the first negative cohomology of
\(L_{B/\Z}\) vanishes. Indeed \(B\) is the filtered union of rings
of integers of number fields, flat over each of them by
torsion-freeness over a Dedekind domain. Each such ring is locally
a complete intersection over \(\Z\) (a regular quotient of a
regular local polynomial presentation). The degree \(-1\)
cohomology is a submodule of a locally free module and vanishes
generically by separability. The cotangent complex commutes with the filtered colimit of the
rings of integers. Extension of scalars to \(B\) is flat at each
finite stage, so the degree \(-1\) group remains zero. The transitivity sequence for
\(\Z\to D\to B\) now injects \(H/H^2=H^{-1}(L_{B/D})\) into
\(\Omega^1_{D/\Z}\otimes_D B\) with cokernel
\(\Omega^1_{B/\Z}\) \cite{Cot}. This cokernel vanishes over \(K\).
\end{proof}

\begin{thm}\label{extension}
With \(L=C\cap W\) there is a canonical \(G\)-equivariant exact
sequence of \(B\)-modules
\[
                    0\longrightarrow L\longrightarrow C
                     \longrightarrow V/W\longrightarrow 0 .
\]
For every positive integer \(n\), \(L/nL\to C/nC\) is an
isomorphism.
\end{thm}
\begin{proof}
The class of \(c_{p,e}\) maps in \(V\) to
\(d\log e/(e_p-1)\) by the displayed factorization of \(\mu_e\).
It belongs to \(L\) and generates \(C/p^m C\) as a \(B/p^m\)-module
by Theorem~\ref{completion}. Hence \(C/L\) is divisible by every
prime. It embeds in \(V/W\) and spans that space after rationalization,
so equals it. Since \(L\) is saturated, the asserted maps modulo
integers are injective as well.

\end{proof}

\section{Exactly which first-order families are global?}
Write \(N_p=I_p/I_p^2\), and use \(w_p\) also for the induced
linear map \(V=C\otimes_B K\to N_p[1/p]\). Rationalization here
means inverting the nonzero integers. Put \(t_p=w_p(\mu_e)\).
It is a basis over \(S_p[1/p]\). The notation \(d\log x\) for
\(x\in M^{\rm gp}\) is in \(V\), so its image is defined even
if the corresponding class is not integral.

\begin{thm}\label{detection}
The map \(V\to\prod_p N_p[1/p]\) is injective. For a fixed prime
\(p\), its single component has kernel contained in \(W\).
Moreover
\[
  C=\{v\in V:w_p(v)\in N_p\text{ for every }p\},\qquad
  D/H^2\lhook\joinrel\longrightarrow\prod_p A_p/I_p^2 .
\]
In particular the real derivative below is determined on global
first-order data by the full finite family, despite vanishing on
the submodule inducing every finite reduction.
\end{thm}
\begin{proof}
The first coordinate gives \(M^{\rm gp}/T=K^\times\). For surjectivity
on nonintegral elements write the element as a ratio and choose
two systems. Thus modulo \(W\) any \(v\) has an expression
\(\sum_{i=1}^r a_i\,d\log x_i\) with \(b_i=x_{i,1}\) multiplicatively
independent modulo torsion. Choose a number field \(F\) containing
all \(a_i,b_i\) and the coefficients of the remaining finite sum
in \(W\). For \(g\in\Gal(K/F K_{\rm cyc})\), write
\(\kappa_i(g)\in\Z_p\) for the \(p\)-component of \(gx_i/x_i\)
in the frame \(e\). Then
\[
             w_p(gv-v)=\Big(\sum_i a_i\kappa_i(g)\Big)t_p .
\]

The needed Kummer spanning is standard in this setting
(compare Perucca--Sgobba \cite{PS}); we give the short argument
used here. If the Kummer vectors
do not span \(\Q_p^r\), take a nonzero annihilator
\(\lambda\in\Z_p^r\). For each \(m\), choose integer representatives
\(l_i\) modulo \(p^m\) of its coordinates. The element
\(y=\prod_i x_{i,p^m}^{l_i}\) belongs to \(F K_{\rm cyc}\).
Choose one \(\sigma\in\Gal(F K_{\rm cyc}/F)\) with cyclotomic
character at \(p\) different from one, and put
\(d=v_p(\chi_p(\sigma)-1)\). This is finite since \(F\) is finite.
For the cocycle \(c(\tau)=\tau(y)/y\) with values in
\(\mu_{p^m}\), written additively, commutativity gives
\[
 (\chi_p(\sigma)-1)c(\tau)=(\chi_p(\tau)-1)c(\sigma).
\]
Removing the unit factor shows that \(p^dc\) is a coboundary.
Thus \(y^{p^d}\) times a root of unity of order dividing \(p^m\)
lies in \(F\). In particular \(\prod b_i^{p^d l_i}\) is a
\(p^m\)-th power in \(F^\times\).

Use the group of units outside the finite support of the \(b_i\).
It is finitely generated by the valuation map and Dirichlet's
unit theorem \cite{Lang}. The root just obtained belongs to it.
Modulo its torsion the columns of the \(b_i\) form an integer
matrix of rank \(r\). Reduction at all \(m\) shows that the
matrix kills \(p^d\lambda\) over \(\Z_p\), a contradiction.
This proves the spanning assertion, also for units and at two.

If \(w_p(v)=0\), equivariance and the displayed formula, followed
by inversion of a full-rank matrix of Kummer vectors, force each
\(a_i=0\). Here \(F\) embeds into \(S_p[1/p]\).
It remains to detect \(W\). In the frame \(e\) one has
\[
 W=K\otimes_\Q\mathbb A_f,\qquad
 \mathbb A_f=\widehat{\Z}\otimes_\Z\Q ,
\]
where the identification uses flatness of \(K\) over \(\Z\) and
the inclusion \(T\subset M^{\rm gp}\). The \(p\)-map is projection
on the finite adele factor followed by multiplication by \(t_p\).
For a finite coefficient field \(F\), the map
\(F\otimes_\Q\Q_p\to S_p[1/p]\) is injective. Indeed
\(\OO_F\cap p^m B=p^m\OO_F\) for every \(m\), so completion is
injective. Taking a rational basis of \(F\) now shows that the
full product detects \(W\). Keeping all places above \(p\) in
this step matters.

Finally if the images of \(v\) are integral, choose a positive
integer \(n\) with \(nv\in C\). At each \(p^m\Vert n\),
Theorem~\ref{completion} implies \(nv\in p^m C\). Chinese
remaindering gives \(nv\in nC\), so \(v\in C\).
For a class of \(D/H^2\) in the kernel of all first jets,
its value in \(B\) vanishes by ordinary separatedness, and
its remaining conormal class vanishes by injectivity.
\end{proof}

\begin{cor}\label{nonsplit}
The sequence of Theorem~\ref{extension} has no \(B\)-linear
splitting, even after forgetting \(G\).
\end{cor}
\begin{proof}
A complementary copy of \(V/W\) would be divisible by every
positive integer. Each map to \(N_p\) would therefore kill it,
as \(N_p\) is \(p\)-adically separated. Joint detection forces
such a complement to be zero. But a coherent system of roots of
\(2\) gives a nonzero class in \(V/W=K\otimes_{\Z}K^\times\).
\end{proof}

\textbf{Image test.}
Given integral \(z_p\in N_p\), choose a frame \(e\) as above.
The family is global if and only if there are finitely many
\(x_i\in M^{\rm gp}\), scalars \(a_i\in K\) and one number field
\(F\) such that
\[
 \left(\frac{z_p-\sum_i a_i w_p(d\log x_i)}{t_p}\right)_p
                         \in F\otimes_\Q\mathbb A_f
                 \ \subset\ \prod_p S_p[1/p].
\]
Indeed the right side is exactly the image of the cyclotomic
part with coefficients in \(F\), and integrality then suffices by
the theorem. Changing a root system of the same number changes
only that part. This is a characterization with a finite global
expression, not an algorithm for finding it.

\begin{prop}\label{sharp}
The first-order detection bound is sharp. For every \(n\ge3\),
\(D/H^n\to\prod_p A_p/I_p^n\) has nonzero kernel.
\end{prop}
\begin{proof}
Take the product \(m_pm_q\) for two distinct primes, defined
explicitly in the next section. Its factors have independent
logarithmic differentials in \(V\) by their disjoint primary
coordinates. To see the product survives modulo \(H^3\), take
a \(K\)-linear functional on \(V\) sending both to one, and let
\(l(x)\) be its value on \(d\log x\). The multiplicative substitution
\(\langle x\rangle\mapsto x_1(1+l(x)u+l(x)^2u^2/2)\) into
\(K[u]/u^3\) maps \(H\) into \((u)\) and the product to \(u^2\).
Every finite evaluation kills that product identically.
\end{proof}

\section{The rational kernel at every jet order}\label{jets}
Put \(D_n=D/H^n\) and
\[
 P_n=\operatorname{im}\left(D_n\longrightarrow
                         \prod_p A_p/I_p^n\right),\qquad
 R=K\otimes_\Q\mathbb A_f.
\]
Write \(w(a)\) for the element of \(W\) corresponding to \(a\in R\)
in the frame \(e\), so \(w(1)=d\log e\). The following description
is independent of the frame as a quotient by an evaluation kernel.
All symmetric degrees below are truncated at degree \(n\), meaning
that degrees at least \(n\) are set to zero.

\begin{thm}\label{alljets}
There are compatible identifications
\[
 \begin{split}
 D_n[1/\Z_{\ne0}]&\simeq {\rm Sym}^{<n}_K(V),\\
 P_n[1/\Z_{\ne0}]&\simeq {\rm Sym}^{<n}_K(V)/
   (w(a)w(b)-w(ab)w(1):a,b\in R).
 \end{split}
\]
Here \( [1/\Z_{\ne0}]\) denotes rationalization. Inside the
rational image, \(P_n\) consists of exactly the families integral
at every prime. Its reduction modulo \(p^m\) is \(A_p/(p^m,I_p^n)\).
The integral kernel in \(D_n\) is the inverse image of the displayed
quadratic ideal under rationalization.
\end{thm}
\begin{proof}
Over \(\Q\) the augmentation to \(K\) has a unique section in
each nilpotent thickening. Lift the finite separable subfields by
formal étaleness, then take the union. Denote the section by
\(\sigma\). The first isomorphism sends the degree-one variable
\(d\log x\) to \(\log(\langle x\rangle/\sigma(x_1))\).
Ratios of monoid elements are allowed since their residues are
nonzero. The inverse sends \(\langle x\rangle\) to
\(x_1\exp(d\log x)\). Both series are finite here, and the maps
are inverse by the uniqueness of the coefficient section.

In the rational \(p\)-jet ring let \(T_p=\log w_p(\langle e\rangle)\).
The variable \(w(a)\) evaluates to \(a_p T_p\), where \(a_p\)
uses the coefficient section on \(K\) and ordinary \(p\)-adic
scalars on the adele factor. To check this for a \(p\)-adic
exponent, approximate by integers modulo \(p^m\). The logarithm
of the error is \(p^m\) times a logarithm with denominator bounded
by a common multiple of \(1,\ldots,n\). The integral jet ring is
\(p\)-adically separated and complete by its finite filtration
with graded pieces \(S_p\). Thus every indicated quadric vanishes,
including its higher-order terms.

Choose a \(K\)-linear complement of \(W\) with basis coming from
lifts of a rational basis of \(K^\times\otimes_\Z\Q\).
In a finite expression denote these extra variables by \(X_i\).
Their first coordinates \(b_i\) are multiplicatively independent
modulo torsion. In the proposed quotient every homogeneous degree
\(d\) expression takes the form of a polynomial in the \(X_i\)
and a symbol \(T\). A term \(aT^j\) for \(j>0\) means
\(w(a)w(1)^{j-1}\), with \(a\in R\). The coefficients of pure
\(X\)-terms lie in \(K\). Indeed the quadratic relations collect
any product of positive cyclotomic degree in this form.

Suppose such an expression, possibly in several degrees, vanishes
on all rational jets. In the least remaining degree \(d<n\) pass
to \(I_p^d/I_p^{d+1}\) rationally and divide by \(t_p^d\), using
the associated graded of the principal regular ideal. The result
is the polynomial with \(T=1\) evaluated at
\(X_i=w_p(d\log x_i)/t_p\) in \(S_p[1/p]\). Choose a single
number field \(F\) containing the \(b_i\) and the finitely many
algebraic coefficients in all adele expressions. The subgroup
fixing \(F K_{\rm cyc}\) fixes the coefficients and translates
the arguments by the Kummer vectors in the proof of
Theorem~\ref{detection}. These contain all integer combinations
of a \(\Q_p\)-basis, since the Kummer map on that subgroup is
additive. Vanishing on a translate of this grid forces the
polynomial to vanish identically, by successive univariate
interpolation with invertible integer differences over the
\(\Q_p\)-algebra \(S_p[1/p]\). At fixed degree the exponent of
\(T\) is determined by the monomial in the \(X_i\). Thus every
coefficient vanishes at \(p\), and varying \(p\) detects \(R\)
by Theorem~\ref{detection}. Removing this degree and iterating
proves the kernel assertion. The argument includes \(d=0\).

For integrality, represent a rational family by \(y/N\) with
\(y\in D_n\), \(N>0\). If its values are integral, then for every
\(p^m\Vert N\) the image of \(y\) vanishes modulo \((p^m,I_p^n)\).
By Theorem~\ref{completion}, \(y\in p^mD_n\), hence \(y\in ND_n\).
This gives an integral representative. The same divisibility
argument for \(p^m\) proves the reduction claim. Finally the
integral targets are torsion-free by their filtrations, so testing
the kernel rationally loses nothing.
\end{proof}

The resulting system retains all finite integral jets and maps to
the radial jets at every order, since all the \(w(a)\) there have
zero logarithm. It has a sharp limitation even before inverting
the period. At the rational augmentation its conormal is still
\(V\), since the defining relations start in degree two. In
particular the marked ideal on this rational formal object cannot
be Cartier. Any first-order comparison by a single line would lose
the independently detected directions of Theorem~\ref{detection}.
This conclusion concerns the common augmentation, not a local
Fontaine mark.

\section{Radial evaluation and a localization obstruction}
For a complex embedding \(\iota:K\to\mathbf C\) take the analytic
family of characters
\[
 b_{\iota,s}(\langle x\rangle)=
       \iota(x_1)\exp((s-1)\log|\iota(x_1)|).
\]
It is multiplicative, commutes with conjugation in the sense of
conjugating the embedding and the parameter, and at \(s=1\)
recovers the marked evaluation. This is the radial direction in
the spirit of Connes--Consani \cite{CC}. Differentiating on \(H\)
gives a \(B\)-linear map \(C\to\mathbf C_\iota\) by the product
rule. It vanishes on \(L\), since the induced functional on \(V\)
sends \(d\log x\) to \(\log|\iota(x_1)|\). For a coherent root system \(x\) of \(2\), it sends
\(\langle x\rangle-2\) to \(2\log 2\).
Consequently the vector space quotient in that theorem is nonzero.
The map on \(C\) cannot be recovered by any one reduction
\(C/nC\).

More generally a first-order multiplicative lift of the marked
character over \(\mathbf C[\tau]/\tau^2\) has the form
\(\iota(x_1)(1+\tau l(x))\) for an additive character of the
multiplicative monoid. If \(l|_T\) is continuous for the profinite
topology, it is zero by compactness, since \((\mathbf C,+)\)
has no nonzero compact subgroup. So the vanishing on \(L\)
holds for every such lift. This is a restriction on a specified
class of real realizations. It does not characterize a full
archimedean theory of shtukas.

\begin{thm}\label{split}
The family of all \(w_p\), even together with all \(b_{\iota,s}\),
is not jointly injective on \(D\). Moreover let \(P\) be a finite
set of at least two primes and \(E_p\) nonzero \(A_p\)-algebras
in which \(w_p(\mu_e)\) is invertible. Suppose
\[
                  D\longrightarrow U\lhook\joinrel\longrightarrow
                        \prod_{p\in P}E_p
\]
realizes the indicated evaluations, and \(\mu_e\) is invertible in
\(U\). Then \(U\) contains every branch idempotent. In particular
its spectrum is disconnected.
\end{thm}
\begin{proof}
Write \(e^{(p)}\in T\) for the element keeping only the \(p\)-primary
part of \(e\) and put \(m_p=\langle e^{(p)}\rangle-1\).
The \(p\)-power coordinates of \(e^{(p)}\) agree with those of
\(e\), whereas its \(q\)-power coordinates for \(q\ne p\) are
all one. Thus \(w_p(m_p)=w_p(\mu_e)\) and \(w_q(m_p)=0\).
Every radial character kills \(m_p\). For \(p\ne q\) the product
\(m_pm_q\) is nonzero in the domain \(D\), yet dies everywhere.
Finally \(m_p/\mu_e\) has exactly the values of the branch
idempotent. Injectivity proves all the idempotent relations in \(U\).
\end{proof}

The last assertion even holds for individual geometric realizations
of the \(E_p\). It is important that the primary systems are present,
and that the inverse is present in the source. It does not apply to
an attachment with an additional component on which the denominator
vanishes, or to all connected topoi. Conversely, chasing connectedness
by keeping all of \(D[1/\mu_e]\) retains the nonzero kernel above.
A real puncture cannot invert \(\mu_e\) in the radial family.

\section{Exact integral interpolation}
For a positive rational number \(a\), write \(F_a\langle x\rangle
=\langle x^a\rangle\), \(\theta_a=\theta F_a\), and
\(H_a=\ker\theta_a\). These powers are automorphisms because all
positive integer powers on \(M\) are invertible. Each evaluation is
surjective and \(H_a=F_{1/a}H\).

\subsection{Two marks}
Scale both frequencies to coprime integers \(a,b\).
If both exceed one, for a primitive root system of unity \(e\)
the symbol \(\langle e^{1/a}\rangle-1\) vanishes at \(a\)
and takes value \(\zeta-1\) for a primitive \(a\)-th root at
\(b\). This divides \(a\) by the geometric sum. Surjectivity
puts \(a\), and symmetrically \(b\), in the sum of ideals.
For \(1,m\) the image \(\theta_m H_1\) contains each
\((1+z)^m-1-z^m\) by lifting the three terms separately.
Localize at any maximal ideal of \(B\). Its residue field is
algebraically closed by lifting and factoring monic polynomials.
Vandermonde inversion on \(m+1\) distinct residues extracts
all intermediate binomial coefficients. Their gcd is one
unless \(m=p^k\), when it is \(p\): reduce the binomial
modulo each prime using the prime-to-characteristic part
of \(m\), and use
\(\binom{p^k}{p^{k-1}}=p\binom{p^k-1}{p^{k-1}-1}\)
with second factor a unit modulo \(p\). Conversely
\(\theta_{ap^k}f\equiv(\theta_a f)^{p^k}\bmod pB\).
Thus for distinct marks the joint quotient is zero except
at a prime-power ratio, when it is \(B/pB\) via the
\emph{later} evaluation. Earlier values map there by the
surjective, generally noninjective Frobenius power. In particular the image
for two marks is the fibre product, by the two-ideal exact
sequence. The orientation is essential.

\begin{thm}\label{simple}
Order finitely many distinct positive rational marks increasingly.
At each prime \(p\) group them by ratio in \(p^\Z\). In each
group write them \(a p^{n_i}\) with \(0=n_0<n_1<\cdots\).
A tuple \(y\in B^{\rm marks}\) comes from \(D\) precisely
when the following recursion gives elements of \(B_{(p)}=
B\otimes\Z_{(p)}\) in each group:
\[
 u_0=y_0,\qquad
 u_i=\frac{y_i-\sum_{h<i}p^h u_h^{p^{n_i-n_h}}}{p^i}.
\]
Only primes occurring in prime-power ratios need testing. Adding mark
\(b\) after its predecessors adds to the cokernel a kernel
isomorphic as an additive group to
\(B/(\prod_p p^{r_p})B\), where \(r_p\) counts its earlier
\(p\)-neighbors.
\end{thm}
\begin{proof}
Localize at \(p\). Distinct groups are comaximal by the pair
calculation. After rescaling, the map within a group is the
additive span of \((x^{p^{n_i}})_i\), \(x\in B\).
The recursion describes selected-coordinate Witt ghosts with
the powers of \(p\) counted by the number of selected marks.
For clarity, the following direct argument avoids assuming
that a subsequence of ghosts is a full Witt vector.

At earlier mark \(a p^{n_h}\) take the translate of the
cyclotomic sum \(c_e=\sum_{j=0}^{p-1}\langle e^{1/p}\rangle^j\)
by \(F_{1/(a p^{n_h})}\). It vanishes there and evaluates
to \(p\) at every later group mark. The product over \(h<i\)
therefore realizes a column with zero prefix and constant
\(p^i\) tail. Multiply by a symbol of value \(u_i\) at mark
\(i\), giving the desired tail powers. For localized \(u_i\)
one can first work with integral values: the recursion on
an integral input, when successful, has denominators only
powers of \(p\), so each \(u_i\) lies in \(B\).
Necessity follows from the kernel calculation below: after
subtracting earlier columns a zero prefix forces divisibility
by \(p^i\). Localization at every rational prime detects zero
in any additive cokernel. This proves the image statement.

Here is the kernel calculation including higher orders.
For thicknesses \(t_a\ge1\) use the actual quotients
\(D/H_a^{t_a}\). Projection of the joint cokernel onto
the preceding cokernel is onto, with kernel
\[
 Q_b=D/\left(H_b^{t_b}+\bigcap_{a<b}H_a^{t_a}\right).
\]
This follows by subtracting a lift of the preceding values.
The product of the preceding ideals lies in the intersection,
so \(Q_b\) is killed by a nonzero integer: the pair sums
contain a prime or one, and raising to \(t_a+t_b-1\)
suffices for the powered pair. Multiply the resulting
integers modulo \(H_b^{t_b}\). It remains to compute at \(p\).

Use \(w_p F_b\) from Theorem~\ref{completion} into
\(A=A_p\). Modulo \(p^m,H_b^{t_b}\)
this identifies the quotient with \(A/(p^m,\xi^{t_b})\)
for every \(m\), where \(\xi\) generates the Fontaine kernel.
An earlier neighbor \(a=b/p^j\) generates there the ideal
of \(\varphi^j\xi\): take
\(\xi=[p^\flat]-p\) with the chosen sharp \(p\).
Its image modulo \(\xi\) is \(p^{p^j}-p\), a unit times \(p\).
The different translated generators are mutually regular
modulo one another in the required order, by applying inverse
Frobenius to the earlier power of \(\varphi\) and using
\(p\)-torsion-freeness of \(S_p\). Regularity
persists modulo powers by the successive principal filtration.
Thus inside \(A\) the intersection of their powers is their
product, by cancellation one factor at a time.

In using this argument send an element of the intersection
to \(A\) \emph{before} truncating. Its image is divisible by
the product there. Conversely products of the original ideals
generate that product modulo the truncation, since the finite
comparison is surjective. Nonneighbors can be discarded
modulo \(p^m,H_b^{t_b}\) by comaximality. With
\(g=\prod_{a=b/p^j}(\varphi^j\xi)^{t_a}\) and
\(R_p=\sum_{a=b/p^j}t_a\), it follows for sufficiently large
\(m\) that
\[
 (Q_b)_{(p)}\simeq A/(\xi^{t_b},g).
\]
Indeed \(p^{R_p t_b}\) kills the right side since
\(g\bmod\xi\) is a unit times \(p^{R_p}\).
The \(\xi\)-filtration has \(t_b\) graded pieces
\(B/p^{R_p}B\): \(\xi\) is regular modulo \(g\)
by reducing \(g\) modulo \(\xi\) and cancelling.
For \(t_b=1\) the image ideal is exactly \(p^{R_p}B_{(p)}\).
This proves the kernel assertion and the necessity used above.
\end{proof}

In particular for \(a,ap,ap^2\) take
\(y=(0,0,p)\). Every pair passes, but the third coordinate
must be divisible by \(p^2\). The full conditions use
\(u_1=(y_1-y_0^p)/p\) and
\(y_2\equiv y_0^{p^2}+p u_1^p\bmod p^2\).
For \(a,ap,aq,apq\) with different primes the four edges
suffice: each localized group has at most two members.
There is no diagonal prime-power ratio.

\subsection{Indices over a number field}
For simple marks intersect the image with \(\OO_F^n\) for
a number field \(F\subset K\). The recursion stays in \(F\).
At each prime the projection to earlier admissible entries
is onto locally, since the prescribed next residue belongs
to \(\OO_{F,(p)}\). One may work with global integral
prefixes and solve for the last coordinate by ordinary CRT
at all incident primes. Thus the log index divided by
\([F:\Q]\) is exactly \(\sum_{a<b,\ b/a=p^j}\log p\).
For thick marks the displayed filtration defines a normalized
graded size by taking \(\OO_F/p^{R_p}\) in each graded piece.
It is \(\sum_{a<b,\ b/a=p^j} t_a t_b\log p\).
Indeed these subgroups inject by integrality, exhaust the
pieces over the directed system and have order
\(p^{R_p[F:\Q]}\). This is a graded normalization, not
a canonical finite lattice splitting the thick extension.
In particular the gap \(j\) does not multiply the index. The test tuple \((0,0,p)\) shows why the
sum over pairs is not a count of independent pairwise tests.

\subsection*{Methodology}
AI assistance was used to organize this manuscript, check proof
exposition, and screen references. The proofs do not depend on
computer calculations. This assistance is not independent
mathematical review.

\end{document}